\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in,top=.9in,bottom=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{txfonts}
\usepackage{microtype,graphicx,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A 3.01-Approximation Algorithm for the k-Delivery Traveling Salesman Problem},
  pdfauthor={Jiajun He and Guochuan Zhang},
  pdfkeywords={k-delivery TSP, approximation algorithms, spanning trees, electrical flows}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\pre}{\OPT_{\mathrm{pre}}}
\newcommand{\nonp}{\OPT_{\mathrm{np}}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\cost}{\mathcal{A}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Frob}{\mathrm{F}}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi.org/#1}}}
\allowdisplaybreaks[1]
\title{A 3.01-Approximation Algorithm for the $k$-Delivery\\Traveling Salesman Problem}
\author{Jiajun He and Guochuan Zhang\footnote{Corresponding author (\href{mailto:zgc@zju.edu.cn}{\nolinkurl{zgc@zju.edu.cn}}).}}
\date{(College of Computer Science, Zhejiang University)}
\makeatletter
\renewcommand{\maketitle}{%
  \begin{center}
    {\LARGE\bfseries \@title\par}
    \vspace{.7em}{\normalsize \@author\par}
    \vspace{.4em}{\normalsize \@date\par}
  \end{center}\vspace{.6em}}
\makeatother

\begin{document}
\maketitle

\begin{abstract}
Given a metric graph in which each vertex either supplies or requires one item, we consider the problem of transporting all items from pickup points to delivery points using a vehicle of capacity $k$. All items are identical. The objective is to minimize the total distance traveled by the vehicle. This problem is referred to as the $k$-delivery TSP. He and Zhang gave a $3.25$-approximation algorithm by first constructing a TSP tour and then matching points selected according to the cumulative net supply modulo $k$. In their analysis, the cost of the tour and the transportation cost are bounded separately. However, an edge traversed by the vehicle to visit a point may also be used to transport items. This motivates us to take the transportation requirements into account when constructing the tour. We first obtain a fractional tour which also specifies a flow from pickup points to delivery points. We then choose a spanning tree and adjust the flow according to the edges of the tree. This yields a deterministic $3.01$-approximation algorithm. The resulting tour is nonpreemptive and the approximation guarantee holds with respect to an optimal preemptive tour.
\end{abstract}


\section{Introduction}\label{sec:intro}

In vehicle routing problems with pickups and deliveries, a vehicle collects goods at supply points and delivers them to demand points subject to its capacity constraint~\cite{PDH}. If all items are identical, any item collected at a supply point can be delivered to any demand point. This gives us some freedom in choosing where to deliver an item. However, even if a short tour through all the points is given, we may still have difficulty serving them in the order of the tour. For instance, the vehicle may encounter more pickup points than its capacity allows before reaching the first delivery point.

\paragraph{Problem statement.}
Let $G=(V,E)$ be a complete undirected graph with nonnegative edge costs $d(u,v)$ satisfying the triangle inequality. The vertex set $V$ is partitioned into a set $V^+$ of positive points and a set $V^-$ of negative points, where $|V^+|=|V^-|=n\geq1$. Each positive point supplies one item and each negative point requires one item. All items are identical. Let $N=2n$ and put $s(v)=1$ if $v\in V^+$ and $s(v)=-1$ otherwise. Points at the same location are represented by distinct vertices at distance zero. For the running time analysis, we assume that the distances are rational numbers given in binary.

A vehicle of integer capacity $k\geq 1$ \emph{serves} a positive point by picking up its item and a negative point by delivering one item to it. It may visit a point more than once and serves each point exactly once. The starting point can be chosen arbitrarily. The vehicle must start empty and return empty, and its load must remain between $0$ and $k$ throughout the tour. The objective is to minimize the cost of the tour. This problem is referred to as the $k$-delivery traveling salesman problem ($k$-delivery TSP).

In a preemptive tour, an item may be dropped at an intermediate location and picked up later. In a nonpreemptive tour, each item stays on the vehicle from its pickup to its delivery. We construct nonpreemptive tours. Let $\pre$ and $\nonp$ denote the optimal preemptive and nonpreemptive tour costs, respectively. Clearly, $\pre\leq\nonp$.

\paragraph{Related work.}
The $k$-delivery TSP is NP-hard since it contains the metric TSP as a special case. Indeed, place a positive point and a negative point at each city. The vehicle can pick up and immediately deliver an item at each city, so an optimal tour has the same cost as an optimal TSP tour.

Chalasani and Motwani~\cite{CM} constructed two TSP tours, one containing the positive points and the other containing the negative points. They partitioned the tours into segments and matched the pickup segments with the delivery segments, obtaining a $9.5$-approximation algorithm. Anily and Bramel~\cite{AB} improved the approximation ratio to $7-3/k$. Charikar, Khuller, and Raghavachari~\cite{CKR} used a single tour through both positive and negative points. By partitioning this tour according to the cumulative net supply and matching the resulting segments, they obtained approximation factors of $5$ for even capacities and $31/6$ for odd capacities greater than one. Wang et al.~\cite{WLX} and Bhattacharya and Hu~\cite{BH} studied the problem on paths and trees. Gan and Zhang~\cite{GZ} solved the problem on a circle in polynomial time.

He and Zhang~\cite{HZ} reorganized the segments and matching edges in the algorithm of Charikar et al.~\cite{CKR} and obtained a $4$-approximation algorithm. They further improved the approximation ratio to $3.25$ by matching points selected according to the cumulative net supply modulo $k$. In their point-matching algorithm, the vehicle traverses each edge of the reference TSP tour once and each matching edge twice. Let $T$ be the cost of the reference tour and $B$ the cost of a minimum-weight perfect matching between the original positive and negative points. He and Zhang~\cite[Section~3]{HZ} showed that the cost of the resulting tour is at most
\begin{equation}\label{eq:old}
  \frac32 T+\frac{2B}{k}.
\end{equation}
They used the algorithm of Christofides~\cite{Christofides} to obtain $T\leq 3\pre/2$. Together with $2B/k\leq\pre$~\cite[Lemma~9]{HZ}, this gives the approximation ratio of $3.25$.

Their analysis bounds the two terms in~\eqref{eq:old} separately. However, if an edge of the reference tour can also be used to transport items, the additional travel needed to serve the points may be smaller. In fact, given a preemptive tour, He and Zhang~\cite[Section~4]{HZ} used the loads on its edges to construct a nonpreemptive tour of at most twice its cost. In the approximation problem, both the tour and the loads are unknown. This motivates us to ask whether we can improve the approximation ratio by taking the transportation requirements into account when constructing the reference tour.

\paragraph{Our results.}
We present a deterministic $3.01$-approximation algorithm for the $k$-delivery TSP. More precisely, we construct in polynomial time a nonpreemptive tour whose cost is at most $165889/55125$ times that of an optimal preemptive tour. We also show that the same guarantee holds with respect to the value of a linear programming relaxation.

We first obtain a fractional tour which specifies both the weights of the edges and a flow from positive points to negative points. Deleting one point gives a fractional spanning tree on the remaining points. When choosing a spanning tree, we would like to send more flow along the selected edges. To do so without changing the net supply at any point, we use electrical flows to make the adjustment a circulation. We then bound the cost of the tree and the adjusted flow together.

\section{Constructing a Tour from a Spanning Tree and a Flow}\label{sec:joint}

\subsection{Overview of the Algorithm}

The algorithm consists of the following three steps. Ties are broken by a fixed ordering of the points and edges.

\paragraph{Step 1. Construct a fractional tour.}
We assign a nonnegative weight to each directed edge. Ignoring the directions, we require the total weight incident to each point to be two and the weight across each nontrivial cut to be at least two. We also require the outgoing weight minus the incoming weight at $v$ to be $2s(v)/k$. Among such assignments, we choose one of minimum cost.

\paragraph{Step 2. Choose a spanning tree and adjust the flow.}
We delete a point and its incident edges. On the remaining points, the edge weights give a convex combination of spanning trees. We choose a tree and adjust the flow by increasing the flow on selected edges and using electrical flows to correct the resulting changes in the net supplies. We then restore the flows on all edges incident to the deleted point and connect it to the tree by a shortest incident edge of positive weight.

\paragraph{Step 3. Construct a nonpreemptive tour.}
We compute a minimum-weight perfect matching on the odd-degree vertices of the tree. Adding the matching edges to the tree gives a connected even multigraph. We follow an Euler tour of this graph and use a second matching to arrange the pickups and deliveries. The first matching makes all degrees even. The second one allows the vehicle to serve the points without exceeding its capacity.

We first consider Step~3. The cost bound obtained in this step explains how the choice of the tree in Step~2 affects the cost of the final tour.

\subsection{The Modulo-\texorpdfstring{$k$}{k} Point-Matching Algorithm}\label{sec:wrap}

He and Zhang~\cite[Section~3]{HZ} applied their point-matching algorithm to a TSP tour. Our reference tour is a closed walk and may visit a point several times. We designate one occurrence of each point, say its first visit, and count its supply or demand only at this occurrence. Each traversal of an edge is considered separately.

Fix a starting point and a traversal direction. For each reference edge $e$, let $F(e)$ be the cumulative net supply before traversing $e$. For each shift $a\in\{0,\ldots,k-1\}$, assign to $e$ the label
\[
 q_a(e)=(F(e)+a)\bmod k.
\]
Let $e^-(v)$ and $e^+(v)$ be the edges entering and leaving the designated occurrence of $v$, respectively. Mark a positive point if its entering edge has label $k-1$, and a negative point if its entering edge has label $0$. Let $z_a(v)=s(v)$ if $v$ is marked and $z_a(v)=0$ otherwise. Then
\begin{equation}\label{eq:wrap}
 q_a(e^+(v))-q_a(e^-(v))=s(v)-kz_a(v).
\end{equation}
At every other occurrence of $v$ the two labels are equal. Summing~\eqref{eq:wrap} gives $\sum_v z_a(v)=0$. Let $M_a$ be the cost of a minimum-weight perfect matching between the marked positive and negative points, with $M_a=0$ if no point is marked.

\begin{lemma}[Point matching on a closed walk]\label{lem:service}
For a reference walk of cost $T$ and a shift $a$, one can construct a nonpreemptive tour of cost at most $T+2M_a$.
\end{lemma}

\begin{proof}
Shortcut the walk to the designated occurrences in their cyclic order. All the edges replaced by one shortcut have the same label. Thus the marked points and $M_a$ remain unchanged, and the resulting TSP tour costs at most $T$. He and Zhang~\cite[Lemma~5]{HZ} showed that, for a TSP tour, the vehicle can serve all points by traversing each tour edge once and each matching edge twice. Their construction applied to the shortened tour gives the claimed bound.
\end{proof}

\subsection{A Joint Bound on the Travel and Transportation Costs}\label{sec:jointbound}

Give each edge copy a fixed orientation for measuring flow. We use $i$ to index edge copies and $d_i$ to denote their costs. The divergence of a flow at a point is its outflow minus its inflow. A negative flow on an edge is sent in the opposite direction. Let $I_i=1$ for each edge copy of the connected even multigraph. We may also have additional edge copies with $I_i=0$ that carry flow only. For $y\in\RR$ and $j\in\{0,1\}$, let
\begin{equation}\label{eq:K}
 K(y,j)=|y|+j\left(1+\frac{(1-|y|)_+^2}{2}\right),\qquad
 t_+=\max\{t,0\}.
\end{equation}

\begin{lemma}[Joint cost bound]\label{lem:K}
Let $g$ be any signed flow satisfying $\Div g(v)=2s(v)/k$ for every $v\in V$. Given an Euler tour of the selected edge copies through all points, we can construct a nonpreemptive tour whose cost $W$ satisfies
\begin{equation}\label{eq:joint}
 W\leq\sum_i d_i K(g_i,I_i).
\end{equation}
\end{lemma}

\begin{proof}
Designate the first occurrence of each point on the Euler tour. For a fixed shift $a$, assign a signed flow $u$ along the tour. On a reference edge $e$ the amount in the direction of travel is
\[
 \frac{2q_a(e)-k+1}{k}.
\]
We change its sign if the traversal is opposite to the fixed orientation. Set $u_i=0$ on all unselected copies. The constant term cancels at each visit, and~\eqref{eq:wrap} gives
\[
 \Div u(v)=\frac{2s(v)}{k}-2z_a(v),\qquad
 \Div\left(\frac{g-u}{2}\right)(v)=z_a(v).
\]
He and Zhang~\cite[Lemma~6]{HZ} bounded $M_a$ by decomposing a directed multigraph into paths. The same argument applies to the fractional flow $(g-u)/2$. Orient the nonzero flows of $(g-u)/2$ in their actual directions, discard flow cycles, and decompose the remaining flow into paths from marked positive to marked negative points. Replacing each path by the edge joining its endpoints gives a fractional perfect matching. By the triangle inequality, this does not increase the cost. By the integrality of the bipartite matching polytope~\cite{Schrijver},
\[
 2M_a\leq\sum_i d_i|g_i-u_i|.
\]

As $a$ ranges from $0$ to $k-1$, the label on any fixed traversal takes each value from $0$ to $k-1$ exactly once. Thus $u_i$ takes the midpoints of the $k$ equal subintervals of $[-1,1]$, in some order. By convexity, the average of $|g_i-u_i|$ on these midpoints is at most
\[
 \frac12\int_{-1}^1|g_i-t|\,\dd t
 = |g_i|+\frac12(1-|g_i|)_+^2.
\]
For an unselected copy the cost per unit length is simply $|g_i|$. Adding the length of the Euler tour and applying Lemma~\ref{lem:service} with the cheapest shift gives~\eqref{eq:joint}. This averaging argument only uses the values taken on one edge at a time.

If the range of the cumulative net supply is at most $k$, we can start just after a minimum and serve all points at their designated occurrences. This costs at most the right-hand side of~\eqref{eq:joint}. Since the range is at most $n$, we need only examine the shifts when $k<n$.
\end{proof}

To see how Lemma~\ref{lem:K} relates to the analysis of He and Zhang~\cite{HZ}, fix a reference tour. Direct a minimum-weight perfect matching of cost $B$ from $V^+$ to $V^-$ and send $2/k$ units on each matching edge. Use separate copies for these edges and assign zero flow to the reference tour. Since $K(0,1)=3/2$, Lemma~\ref{lem:K} gives~\eqref{eq:old}.

Now suppose that a tour edge of length $d$ carries one unit of flow. Using two copies in the analysis costs $d(K(0,1)+K(1,0))=5d/2$, whereas using the same copy costs $dK(1,1)=2d$. More generally, when $|y|\leq1$ we have $K(y,1)=3/2+y^2/2$. Thus a small amount of flow on an edge of the tour increases the bound only quadratically.

Lemma~\ref{lem:K} also gives the twofold conversion of He and Zhang~\cite[Theorem~3]{HZ}. Given a preemptive tour of cost $C$, orient each traversal in its direction of travel. If the vehicle carries $q$ items on traversal $i$, put $g_i=2q/k-1$. The constant terms cancel because the tour is closed, and the temporary drops and pickups cancel at each location. Hence $\Div g=2s/k$, where a location used only for storage has net supply zero. Since $|g_i|\leq1$ and $I_i=1$ for every traversal, Lemma~\ref{lem:K} gives $W\leq2C$.

\subsection{Completing a Spanning Tree}\label{sec:completing}

Suppose that $I$ now denotes the incidence vector of a spanning tree and that $\Div g=2s/k$. Let
\[
 \cost(I,g)=\sum_i d_i K(g_i,I_i).
\]
Let $J$ be the cost of a minimum-weight perfect matching on the odd-degree vertices of the tree. Add the matching edges as new copies carrying zero flow. The resulting multigraph is connected and even. Lemma~\ref{lem:K} yields
\begin{equation}\label{eq:complete}
 W\leq \cost(I,g)+\frac32 J.
\end{equation}
The flow $g$ is used to bound the cost of the matching between marked points. The vehicle's actual loads are determined by the service order in Lemma~\ref{lem:service}.

\section{A Linear Programming Relaxation and the Approximation Guarantee}\label{sec:lp}

\subsection{A Fractional Tour}

Replace every edge $uv$ by the two arcs $uv$ and $vu$. Let $\delta^+(v)$ and $\delta^-(v)$ be the sets of outgoing and incoming arcs at $v$, respectively. For $S\subset V$, let $\delta(S)$ contain all arcs with exactly one endpoint in $S$, in either direction. For a set of arcs $A$, write $y(A)=\sum_{i\in A}y_i$. Consider the following linear program.
\begin{equation}\label{eq:lp}
\begin{aligned}
 Y=\min\quad &\sum_{u\ne v}d(u,v)y_{uv}\\
 \text{subject to}\quad
 &y(\delta^+(v))=1+s(v)/k &&(v\in V),\\
 &y(\delta^-(v))=1-s(v)/k &&(v\in V),\\
 &y(\delta(S))\geq 2 &&(\emptyset\ne S\subsetneq V),\\
 &y_{uv}\geq 0 &&(u\ne v).
\end{aligned}
\end{equation}
Ignoring the arc directions, a feasible solution is a fractional tour of degree two at each point. Keeping the directions, the same solution gives a flow of divergence $2s/k$. The undirected edge weights $\bar y_{uv}=y_{uv}+y_{vu}$ allow us to separate the cut constraints by computing a global minimum cut. Thus, for rational input costs, the linear program can be solved in polynomial time~\cite{GLS}.

To see that $Y\leq\nonp$, shortcut an optimal nonpreemptive tour in the order in which the points are served. For a traversal from $u$ to $v$ carrying $q$ items, assign $q/k$ to $uv$ and $1-q/k$ to $vu$. The total weight assigned is one. If the vehicle arrives at $v$ with load $q^-$ and leaves with load $q^+$, the outgoing weight is
\[
 1-\frac{q^-}{k}+\frac{q^+}{k}=1+\frac{s(v)}{k}.
\]
The incoming weight is $1-s(v)/k$. The cut constraints hold since the tour crosses each nontrivial cut at least twice.

In a preemptive tour, the load may change at several visits to the same point. Shortcutting such a tour in the service order may therefore destroy the above degree equations. Nevertheless, we have the following stronger lower bound.

\begin{lemma}[Lower bound on the preemptive tour cost]\label{lem:pre}
For any preemptive tour of cost $C$, the linear program~\eqref{eq:lp} has a feasible solution of cost at most $C$. In particular, $Y\leq\pre$.
\end{lemma}

\begin{proof}
Fix a preemptive tour of cost $C$. We decompose the loads on its travel steps into $k$ layers. From each layer we construct a tour of cost at most $C$ that visits every point. Each point is served in exactly one layer.

\paragraph{Decomposing the loads.}
Subdivide the tour at each pickup, delivery, temporary drop, and retrieval. Add zero-length travel steps if several operations take place at the same location. Represent each travel step by a directed edge in the direction of travel and assign to it the number of items carried during the step. Different visits to a location correspond to the same vertex, and we keep parallel edges. Distinct service points at the same location are retained as distinct vertices joined as needed by zero-length steps. Locations used only for temporary storage can also be included as vertices.

The loads are integers between $0$ and $k$. Even if fractional storage is allowed, we can take integer loads for this purpose. Indeed, keep the visits in chronological order, with a separate vertex for each visit. The travel arcs have capacity $k$. A storage arc from each visit to the next visit at the same location carries the inventory left there, with capacity $n$. Supplies and demands are placed at the corresponding service visits. The initial and final inventories are zero and the vehicle starts and ends empty. A feasible fractional flow in this network gives an integral one by network flow integrality~\cite{Schrijver}, without changing the route.

When visits to each vertex are identified, temporary drops and retrievals cancel. Thus the net outflow is $s(v)$ at each service point $v$ and zero at all other vertices. Introduce a vertex $o$ and add an arc of flow one from $o$ to every positive point and from every negative point to $o$. The resulting flow is an integral circulation.

We decompose it into $k$ circulations with values in $\{0,1\}$. Suppose that $b$ layers remain, and write $w_i$ for the remaining flow on arc $i$, where $0\leq w_i\leq b$. Assign lower and upper bounds $\lfloor w_i/b\rfloor$ and $\lceil w_i/b\rceil$ to each arc. The circulation $w/b$ is feasible, so an integral circulation satisfying the bounds exists. It is a zero-one circulation, and after it is subtracted, every remaining flow is between $0$ and $b-1$. Repeating this procedure gives the required decomposition. Each auxiliary arc occurs in exactly one layer. Call a service point \emph{active} in the layer containing its auxiliary arc.

\paragraph{Constructing a tour for each layer.}
Fix one layer. Remove the auxiliary arcs and keep \emph{every} travel step of the original tour, including those of flow zero in this layer. Give a step with flow $q\in\{0,1\}$ from $u$ to $v$ the state arc
\[
 (u,q)\longrightarrow(v,q).
\]
At an active positive point $v$, there is one more outgoing than incoming step with load one. Since the tour is closed, there is one more incoming than outgoing step with load zero. Adding the pickup arc $(v,0)\longrightarrow(v,1)$ balances the two states. Similarly, at an active negative point add the delivery arc $(v,1)\longrightarrow(v,0)$. At every other point each state is already balanced.

Form a graph on the weakly connected components of the state arcs. Join two components if one contains $(v,0)$ and the other contains $(v,1)$ for some $v$. This graph is connected since identifying the two states at each vertex recovers the underlying travel route. Choose a rooted spanning tree of this graph. He and Zhang~\cite[Section~3]{HZ} joined cycles by reversing the order of travel and service operations and complementing the loads. We apply this operation to the components at odd depth. In each such component replace every arc from $(u,q)$ to $(v,r)$ by an arc from $(v,1-r)$ to $(u,1-q)$. This preserves balance and leaves the pickup and delivery arcs unchanged. Along each tree edge, exactly one of its two components is reversed, so the two states used to join them now coincide. Thus the state arcs are balanced and connected. They have an Euler tour of cost $C$.

Retain the service occurrence of every active point and one arbitrary occurrence of every other point of $V$. Shortcut the resulting tour to these occurrences, omitting all other visits. The load is constant between successive retained occurrences since every load change occurs at a retained service. Consequently, each shortcut has a well-defined load, either zero or one. The resulting tour visits every point of $V$ once and costs at most $C$.

\paragraph{Averaging the tours.}
Orient every edge traversed with load one in the direction of travel and every edge traversed with load zero in the opposite direction. At an active positive point both edges are now outgoing. At an active negative point both are incoming. At an inactive point one is incoming and one outgoing. Thus the outdegree and indegree at an active point $v$ are $1+s(v)$ and $1-s(v)$, respectively, and both degrees are one at each inactive point. The underlying undirected tour crosses every nontrivial cut at least twice.

Average the directed edge multiplicities over the $k$ layers. Each point is active in exactly one layer. Hence the two degrees at $v$ average to $1+s(v)/k$ and $1-s(v)/k$, respectively. The cut constraints also hold, and the average cost is at most $C$.
\end{proof}

The $k$ layers are used only in the proof. The algorithm solves~\eqref{eq:lp} directly and does not require a preemptive tour.

\subsection{The Cost of the Matching}\label{sec:matching}

Fix an optimal solution $y$ to~\eqref{eq:lp}. The same solution bounds the cost of completing \emph{any} spanning tree into an even multigraph.

\begin{lemma}[Matching the odd-degree vertices]\label{lem:parity}
Let $R$ be the set of odd-degree vertices of a spanning tree on $V$. A minimum-weight perfect matching on $R$ has cost $J\leq Y/2$.
\end{lemma}

\begin{proof}
An $R$-join is a set of edges whose odd-degree vertices are precisely the vertices of $R$. Since $|R|$ is even, any set $S$ with $|S\cap R|$ odd is a nonempty proper subset of $V$. Thus $\bar y/2$ assigns weight at least one to every such cut. By the $R$-join polyhedron theorem of Edmonds and Johnson~\cite{EJ}, there exists an $R$-join of cost at most $Y/2$. Decompose it into cycles and paths pairing the vertices of $R$. Discarding the cycles and shortcutting each path gives a perfect matching of no greater cost.
\end{proof}

It follows from~\eqref{eq:complete} that the matching increases our cost bound by at most $3Y/4$. To obtain an approximation ratio of $3.01$, it therefore suffices to find a spanning tree and a flow of joint cost at most $2.26Y$.

\subsection{Choosing a Spanning Tree and a Flow}\label{sec:reduce}

For each arc of positive weight, take one edge with the corresponding orientation. Two opposite arcs give two distinct parallel edges. We ignore the orientations when computing spanning trees and keep them when computing flows. Let
\[
 S_v=\sum_{i\in\delta(\{v\})}d_i y_i.
\]
Choose a point $r$ maximizing $S_v$, and write $S=S_r$. Since $\sum_v S_v=2Y$, we have $S\geq 2Y/N$.

Delete $r$ and all its incident edges. Write $x$ for the vector of remaining positive weights. We have $d^\top x=Y-S$, and the sum of the coordinates of $x$ is $N-2$. For every nonempty subset $U$ of the remaining $N-1$ points, the total weight of edges with both endpoints in $U$ is
\[
 |U|-\frac12 y(\delta(U))\leq |U|-1.
\]
By the description of the spanning tree polytope~\cite{Schrijver}, $x$ is a convex combination of incidence vectors of spanning trees. Moreover, the degree of every vertex under $x$ is at most two.

The following lemma gives the required joint cost bound. We use $D$ for the vertex-edge incidence matrix with a $1$ at the tail and a $-1$ at the head of each edge. Deleting any one row of $D$ does not affect the equality $Dg=Dx$.

\begin{lemma}[Choosing a spanning tree and a flow]\label{lem:round}
Let $x$ be a positive rational vector in the spanning tree polytope of a loopless multigraph, with fractional degree at most two at every vertex. For $0<\eta\leq 1/1000$, one can find a spanning tree with incidence vector $I$ and a signed flow $g$ such that
\begin{equation}\label{eq:round}
 Dg=Dx,\qquad
 \cost(I,g)\leq(\beta+4\eta)d^\top x,\qquad
 \beta=\frac{20}{9}+\frac{9}{1225}\cdot\frac{101}{20}.
\end{equation}
For nonnegative rational costs and rational $\eta$, the algorithm is deterministic and runs in time polynomial in the input length and $\log(1/\eta)$.
\end{lemma}

We prove Lemma~\ref{lem:round} in Sections~\ref{sec:selection} and~\ref{sec:moments}. We first show how to use it to complete the algorithm.

\subsection{The Approximation Guarantee}

\begin{theorem}[3.01-approximation]\label{thm:main}
For the $k$-delivery TSP, the algorithm constructs in deterministic polynomial time a nonpreemptive tour of cost $W$ satisfying
\[
 W\leq\frac{165889}{55125}Y\leq\frac{165889}{55125}\pre\leq 3.01\pre.
\]
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:round} to the remaining graph with $\eta=1/(1000N)$. If only one point remains, take the empty tree and the empty flow. Restore the flow $y_i$ on every edge incident to $r$, and add a shortest one of these edges to the tree. This gives a spanning tree on $V$. Since the adjustment preserves the divergence on the remaining graph, the divergence of the restored flow is $2s/k$.

Before selecting an edge at $r$, the flow on its incident edges costs $S$. As their total weight is two, a shortest edge costs at most $S/2$. By~\eqref{eq:K}, selecting this edge costs at most an additional $3S/4$. Denoting the joint cost after restoring $r$ by $\cost$, we have
\begin{align*}
 \cost
 &\leq(\beta+4\eta)(Y-S)+\frac74 S\\
 &\leq \beta Y+4\eta Y-\frac12 S
 \leq \beta Y,
\end{align*}
where the last two inequalities use $\beta\geq9/4$ and $S\geq 2Y/N$, respectively. Thus the saving at $r$ covers the error in~\eqref{eq:round}.

Complete the tree as in Section~\ref{sec:completing}. By~\eqref{eq:complete} and Lemmas~\ref{lem:parity} and~\ref{lem:pre},
\begin{equation}\label{eq:final}
 W\leq \cost+\frac32 J
 \leq\left(\frac{20}{9}+\frac{9}{1225}\cdot\frac{101}{20}+\frac34\right)Y
 =\frac{165889}{55125}Y
 \leq\frac{165889}{55125}\pre.
\end{equation}
The linear program and the spanning tree and flow computations take polynomial time. The Euler tour has $O(N)$ edges. The matching on the odd-degree vertices and the matchings on the marked points can be computed in polynomial time~\cite{Schrijver}. By the proof of Lemma~\ref{lem:K}, only the case $k<n$ requires enumerating shifts. The construction is therefore polynomial also when $k$ is given in binary.
\end{proof}

\section{Choosing a Spanning Tree and a Flow}\label{sec:selection}

Asadpour et al.~\cite{Asadpour} used weighted random spanning trees for the asymmetric TSP. Oveis Gharan et al.~\cite{OSS} and Karlin et al.~\cite{KKO} used them for the symmetric TSP. Here the same tree also determines how to adjust the transportation flow.

Consider a fractional spanning tree $x$ as in Lemma~\ref{lem:round}. Suppose first that a random tree with edge probabilities $x_i$ is given. If we keep the flow $x$ unchanged, then
\[
 \EE K(x_i,I_i)=x_i+x_i\left(1+\frac{(1-x_i)^2}{2}\right).
\]
For small $x_i$, this bound is close to $5x_i/2$. We would like to send more flow along an edge when it belongs to the tree and less otherwise. Changing the flow on a single edge, however, changes the net supply at its two endpoints. We use an electrical flow between these endpoints to compensate for the change.

\subsection{Adjusting the Flow}\label{sec:adjust}

Assign a positive rational conductance $c_i$ to each edge $i=1,\ldots,m$. Choose a spanning tree with probability proportional to the product of its edge conductances. Let $I_i$ indicate whether edge $i$ belongs to the tree and put $p_i=\EE I_i$. We choose the conductances so that
\begin{equation}\label{eq:marg}
 |p_i-x_i|\leq\frac{\eta}{m}\min_j x_j\qquad(1\leq i\leq m).
\end{equation}
Section~\ref{sec:marg} shows how to find such conductances in polynomial time, even when $x$ lies on the boundary of the spanning tree polytope.

Delete a row of $D$ and let $b_i$ be column $i$ of the reduced matrix $D$. Put $C=\diag(c_1,\ldots,c_m)$ and
\[
 G=(DCD^\top)^{-1},\qquad H=CD^\top GD,\qquad
 \Pi=C^{1/2}D^\top GD C^{1/2}.
\]
The underlying graph is connected, so the inverse exists. For a flow $u$, $Hu$ is the electrical flow having the same divergence as $u$. Indeed, $GDu$ gives the vertex potentials with one vertex grounded, and $DH=D$. Thus $u-Hu$ is a circulation. The matrix $\Pi$ is an orthogonal projection and $H=C^{1/2}\Pi C^{-1/2}$.

Once a tree has been chosen, we assign the flow
\begin{equation}\label{eq:projection}
 g=x+\frac13(\Id-H)(I-p).
\end{equation}
We first increase the flow on each selected edge by $(1-p_i)/3$ and decrease it on each unselected edge by $p_i/3$. Subtracting the corresponding electrical flow gives $Dg=Dx$ for every tree.

In Figure~\ref{fig:flow}, edges $ab,bc,ac$ have unit conductances and $x=p=(2/3,2/3,2/3)$. Suppose that $ab$ and $bc$ are selected. Then $\Id-H$ projects the initial change $(1,1,-2)/9$ orthogonally onto the line spanned by $(1,1,-1)^\top$. Thus we add a circulation of value $4/27$ along $a,b,c,a$. The flow on $ac$ decreases by the same amount as the increase on each of $ab$ and $bc$.

\begin{figure}[!htb]
\small
\centering
\begin{tikzpicture}[>=Stealth,font=\small,x=1cm,y=1cm,
 vertex/.style={circle,fill=black,inner sep=1.45pt},
 lab/.style={inner sep=1.2pt,fill=white}]
 \foreach \off/\panel/\ab/\ac in {0/{(a) Original flow}/{2/3}/{2/3},
 5.0/{(b) Change in flow}/{4/27}/{4/27},
 10.0/{(c) Adjusted flow}/{22/27}/{14/27}} {
 \begin{scope}[shift={(\off,0)}]
 \node[vertex,label=left:$a$] (a) at (0,0) {};
 \node[vertex,label=above:$b$] (b) at (1.67,1.45) {};
 \node[vertex,label=right:$c$] (c) at (3.34,0) {};
 \draw[->,line width=.9pt] (a)--node[above left,lab] {$\ab$}(b);
 \draw[->,line width=.9pt] (b)--node[above right,lab] {$\ab$}(c);
 \ifdim\off pt=5pt
 \draw[->,dashed] (c)--node[below=2pt,lab] {$\ac$}(a);
 \else
 \draw[->,dashed] (a)--node[below=2pt,lab] {$\ac$}(c);
 \fi
 \node at (1.67,-.90) {\panel};
 \end{scope}}
\end{tikzpicture}
\caption{The solid edges form the tree. Adding the circulation in (b) to the flow in (a) gives the flow in (c).}
\label{fig:flow}
\end{figure}

\subsection{The Flow on a Fixed Edge}\label{sec:fixed}

The transfer-current theorem of Burton and Pemantle~\cite{BP} gives the inclusion probabilities of sets of edges. To obtain the form needed here, we apply the matrix-tree theorem. For indeterminates $t_1,\ldots,t_m$, put $T_0=\diag(t_1,\ldots,t_m)$. Replacing $c_j$ by $c_j(1+t_j)$ in the matrix-tree theorem gives
\begin{equation}\label{eq:generating}
 \EE\prod_j(1+t_j I_j)
 =\frac{\det(DC(\Id+T_0)D^\top)}{\det(DCD^\top)}
 =\det(\Id+\Pi T_0),
\end{equation}
where the last equality follows from $\det(\Id+AB)=\det(\Id+BA)$. Thus the probability that a given set of edges belongs to the tree is the corresponding principal minor of $\Pi$. In particular,
\begin{equation}\label{eq:cov}
 p_i=H_{ii}=\Pi_{ii},\qquad
 \Cov(I_i,I_j)=-\Pi_{ij}^2\quad(i\ne j),\qquad
 \sum_j\Pi_{ij}^2=p_i.
\end{equation}
The last equality follows from $\Pi^2=\Pi$.

Fix an oriented edge $i=ab$. For the rest of this subsection and the next one, all the following quantities refer to $i$. Let
\begin{equation}\label{eq:Z}
 v_j=\frac{H_{ij}}{p_i}=\frac{b_j^\top G b_i}{b_i^\top G b_i},
 \qquad Z=\sum_j v_j(I_j-p_j),\qquad \nu=\sum_j p_jv_j^2.
\end{equation}
Every edge belongs to some spanning tree, so $p_i>0$. If we give $a$ and $b$ potentials $1$ and $0$, respectively, and make the potential harmonic at all other vertices, then $v_j$ is the potential difference along edge $j$ in its fixed orientation. Hence $v_i=1$ and $|v_j|\leq1$ by the maximum principle.

For the cost analysis it is convenient to use $f=g-x+p$. Since $\EE I=p$, we have $\EE f=p$. By~\eqref{eq:projection} and~\eqref{eq:Z},
\begin{equation}\label{eq:f}
 f_i=\frac{I_i+p_i(2-Z)}{3}.
\end{equation}
When $i$ is selected, the first term contributes $1/3$ to the flow. When $i$ is unselected, the flow $f_i$ is nonnegative unless $Z>2$. We next bound the extra cost in these two cases.

\subsection{The Expected Cost of an Edge}\label{sec:edge}

If $I_i=0$, a reverse flow incurs an extra cost proportional to $(Z-2)_+$. To bound its expectation, we will use a multiple of the square of $P(z)=z^2+z/2-2/3$ as an upper bound on $(z-2)_+$. The following two estimates are proved in Section~\ref{sec:moments}.

\begin{lemma}[Moment bounds]\label{lem:moment}
Under the assumptions of Lemma~\ref{lem:round} and~\eqref{eq:marg}, for each edge $i$ the quantities in~\eqref{eq:Z} satisfy
\[
 \nu\leq \frac32+\eta,\qquad
 \EE[P(Z)^2]\leq \frac{101}{20}+10\eta.
\]
\end{lemma}

\paragraph{When the edge belongs to the tree.}
Write $p=p_i$ in this calculation. Since the rows of $\Pi$ have squared norms $p_j$, it follows from~\eqref{eq:cov} that
\[
 \mu=\EE[Z\mid I_i=1]
 =1-p-\frac1p\sum_{j\ne i}v_j\Pi_{ij}^2
 =\frac1p\sum_{j\ne i}(1-v_j)\Pi_{ij}^2.
\]
Hence $0\leq\mu\leq2(1-p)$. To bound the conditional variance, let $-i$ denote the set of indices other than $i$, and set
\[
 \Pi'=\Pi_{-i,-i}-\Pi_{-i,i}\Pi_{i,-i}/p,\qquad
 T'=\diag(v_j)_{j\ne i}.
\]
Indeed, for any set of other edges, its conditional inclusion probability is obtained by adjoining $i$ to the set and dividing the resulting principal minor by $p$. Taking the Schur complement at $i$ gives precisely the corresponding principal minor of $\Pi'$. Thus
\[
 \Var(Z\mid I_i=1)
 =\sum_{j\ne i}\Pi'_{jj}v_j^2-\tr\big((\Pi'T')^2\big)
 \leq\nu.
\]
Here $\Pi'_{jj}\leq p_j$, and the trace is the squared Frobenius norm of the symmetric matrix $(\Pi')^{1/2}T'(\Pi')^{1/2}$ since $\Pi'$ is positive semidefinite. It follows from~\eqref{eq:f} that
\begin{align*}
 9\EE[(1-f_i)^2\mid I_i=1]-4
 &=-4p(2-\mu)+p^2\EE[(2-Z)^2\mid I_i=1]\\
 &\leq -8p^2+p^2(4+\nu)\leq0,
\end{align*}
where we used $2p\leq2-\mu\leq2$ and Lemma~\ref{lem:moment}. Consequently,
\begin{equation}\label{eq:incl}
 \EE[(1-f_i)^2\mid I_i=1]\leq 4/9.
\end{equation}

\paragraph{When the edge does not belong to the tree.}
By~\eqref{eq:f}, the cost of this edge per unit length is
\[
 |f_i|=f_i+\frac{2p}{3}(Z-2)_+.
\]
The second term accounts for flow in the reverse direction. To bound it, observe that
\[
 P(z)^2-\frac{2450}{27}(z-2)
 =\left(z-\frac83\right)^2
 \left(z^2+\frac{19}3 z+\frac{307}{12}\right)\geq0.
\]
The quadratic factor has negative discriminant. Since $P(z)^2$ is nonnegative also for $z<2$, we have $(2/3)(z-2)_+\leq(9/1225)P(z)^2$ for all real $z$.

\paragraph{Combining the two cases.}
For any real $y$, we have
\[
 K(y,1)\leq\frac32+\frac{y^2}{2}=y+1+\frac{(1-y)^2}{2}.
\]
Equality holds in the first inequality for $|y|\leq1$. We therefore obtain a common upper bound in the two cases,
\begin{equation}\label{eq:Q}
 K(f_i,I_i)\leq Q_i(I)
 := f_i+I_i\left(1+\frac{(1-f_i)^2}{2}\right)
       +\frac{9p_i}{1225}P(Z)^2.
\end{equation}
By $\EE f_i=p_i$,~\eqref{eq:incl}, and Lemma~\ref{lem:moment},
\begin{equation}\label{eq:per}
 \frac{\EE Q_i(I)}{p_i}
 \leq 1+1+\frac29+\frac{9}{1225}\left(\frac{101}{20}+10\eta\right)
 \leq\beta+\frac{\eta}{10}.
\end{equation}
The first three terms give $20/9$. The remaining term bounds the extra cost of reverse flows. In particular, the bound $101/20$ in Lemma~\ref{lem:moment} gives the term $(9/1225)(101/20)$ in~\eqref{eq:round}.

\subsection{Choosing the Tree Deterministically}\label{sec:derand}

We can now complete the proof of Lemma~\ref{lem:round}, subject to Lemma~\ref{lem:moment}. Both $Z$ and $f_i$ are affine functions of the incidence vector $I$. Thus $Q_i$ in~\eqref{eq:Q} is a polynomial of degree at most four. This permits us to use the same bound to choose a tree.

Let $Q(I)=\sum_i d_i Q_i(I)$. Consider the edges one by one. At each step, among the choices of positive conditional probability, fix the current indicator to a value for which the conditional expectation of $Q(I)$ does not increase. Such a choice exists since the current conditional expectation is a weighted average of the two possible values. Throughout this procedure we keep $p$, $H$, and the coefficients $v_j$ for each edge fixed.

To evaluate these conditional expectations, expand the polynomials and use $I_j^b=I_j$ for positive integers $b$. Each term then involves the probability that at most four specified edges are present, subject to the choices already made. If the required edges contain a cycle or include a forbidden edge, the probability is zero. Otherwise contract the required forest and delete the forbidden edges, discarding loops. The total weight of the trees satisfying the requirements is the product of the conductances of the required edges times the weighted spanning tree sum of the contracted graph. The latter is given by the matrix-tree theorem. Taking a ratio of two such weights gives the conditional probability. Thus the number of terms and the number of determinant evaluations are polynomial in $m$.

For the resulting tree, $Q(I)\leq\EE Q(I)$. To restore the required divergence we use $g=f+x-p$ as in~\eqref{eq:projection}. For $j=0,1$, the change in $K(y,j)$ is at most the absolute change in $y$, as follows from~\eqref{eq:K}. By~\eqref{eq:marg} we have $\sum_i d_i|x_i-p_i|\leq\eta d^\top x$. Hence
\begin{align*}
 \cost(I,g)&\leq Q(I)+\sum_i d_i|x_i-p_i|\\
 &\leq\left(\beta+\frac{\eta}{10}\right)d^\top p+\eta d^\top x\\
 &\leq\left[\left(\beta+\frac{\eta}{10}\right)(1+\eta)+\eta\right]d^\top x
 \leq(\beta+4\eta)d^\top x.
\end{align*}
All quantities used to choose the tree are rational. In particular, the entries $v_j$ are computed using $H$, and no square roots of conductances are needed. The conductances have polynomial encoding length by Section~\ref{sec:marg}. Clearing denominators in the determinant evaluations and using the determinant expansion gives a polynomial bound on the bit lengths of all minors. The same holds for the entries of $H$, the coefficients in~\eqref{eq:Q}, and the sums of polynomially many terms in the conditional expectations. This proves the claimed running time.

\subsection{Finding the Conductances}\label{sec:marg}

It remains to find conductances satisfying~\eqref{eq:marg}. Asadpour et al.~\cite{Asadpour} adjusted the probabilities of spanning trees by scaling the weights of a set of edges by a common factor. Here we need both upper and lower bounds on the edge probabilities, and $x$ may lie on the boundary of the spanning tree polytope. We choose the set to be scaled according to the differences $p_i-x_i$.

\begin{lemma}[Approximating the edge probabilities]\label{lem:fit}
Let $x$ be a positive rational vector in the spanning tree polytope of a graph with $m\geq1$ edges. For a positive integer $b$, one can find positive rational conductances such that
\[
 \max_i|p_i-x_i|\leq 2^{-b}
\]
in time polynomial in the encoding length of $x$ and in $b$.
\end{lemma}

\begin{proof}
Initially all conductances are one. Compute the marginal probabilities using~\eqref{eq:cov}, and set $y=p-x$. Since every spanning tree has the same number of edges, $\sum_i y_i=0$. If $\|y\|_\infty\leq 2^{-b}$ we are done. This always holds for $m=1$.

Otherwise order the edges so that $y_1\geq\cdots\geq y_m$. Choose $j$ maximizing $a=y_j-y_{j+1}$, and put $S=\{1,\ldots,j\}$. Since $y_1-y_m\geq\|y\|_\infty$, we have $a\geq\|y\|_\infty/m$. The averages on $S$ and its complement differ by at least $a$. Therefore
\[
 y(S)\geq \frac{j(m-j)}{m}a\geq\frac a2.
\]
Multiply all conductances on $S$ by a common factor $t\in(0,1]$ and write $p_i(t)$ for the resulting probabilities. Put $p_t(S)=\sum_{i\in S}p_i(t)$. As $t$ tends to zero, the distribution concentrates on trees containing the smallest possible number $r$ of edges of $S$. Since $x$ is a convex combination of spanning trees, $r\leq x(S)$. Thus $p(S)-r\geq a/2$, and we can choose $t$ so that
\begin{equation}\label{eq:delta}
 \frac a4\leq\delta:=p(S)-p_t(S)\leq\frac{3a}{8}.
\end{equation}

Differentiation of the weighted tree probabilities gives
\[
 \frac{\dd p_i(t)}{\dd\log t}
   =\Cov_t\left(I_i,\sum_{l\in S}I_l\right).
\]
For $i\notin S$ this covariance is nonpositive by~\eqref{eq:cov}. For $i\in S$, use the fact that $\sum_l I_l$ is constant and apply the same argument to the complement of $S$. The covariance is then nonnegative. Thus, as $t$ decreases, the probabilities decrease on $S$ and increase outside $S$, in the weak sense. The total change on each side has absolute value $\delta$.

Write $\Delta=p(t)-p$. We have $y^\top\Delta\leq-a\delta$ and $\|\Delta\|_2^2\leq2\delta^2$. Hence
\begin{equation}\label{eq:decrease}
 \|p(t)-x\|_2^2-\|y\|_2^2
 \leq-2a\delta+2\delta^2\leq-\frac{3a^2}{8}.
\end{equation}

Each iteration consists of this scaling step followed by a rounding step. Appendix~\ref{app:precision} shows that a rational $t$ satisfying~\eqref{eq:delta} can be found by bisection and that the new conductances can be rounded to $O(m(b+m))$ bits each, increasing the squared error by at most $a^2/8$. Both operations take polynomial time.

Combining~\eqref{eq:decrease} with the rounding error shows that each iteration decreases the squared error by at least
\[
 \frac{a^2}{4}\geq\frac{\|y\|_\infty^2}{4m^2}
 \geq\frac{\|y\|_2^2}{4m^3}.
\]
The initial squared error is at most $m$. After $O(m^3(b+\log m))$ iterations it is at most $2^{-2b}$, which implies $\|p-x\|_\infty\leq2^{-b}$. Since the conductances have polynomial encoding length, the probabilities in each iteration can be computed in polynomial time by~\eqref{eq:cov}.
\end{proof}

For~\eqref{eq:marg} choose the smallest positive integer $b$ satisfying $2^{-b}\leq\eta\min_j x_j/m$. This integer is bounded by a polynomial in the encoding length of $x$ and $\log(1/\eta)$. Zero coordinates have already been removed in Section~\ref{sec:reduce}.

\section{Voltage and Moment Bounds}\label{sec:moments}

It remains to prove Lemma~\ref{lem:moment}. We first relate the voltage differences to the fractional degrees of the vertices. We then use the same voltages to bound the fourth moment needed in~\eqref{eq:per}.

\subsection{Two Bounds on the Voltage Differences}\label{sec:voltage}

Fix $i=ab$ as in~\eqref{eq:Z}. Let $h_u$ be the potential at vertex $u$ when $h_a=1$, $h_b=0$, and all other potentials are harmonic. Thus $v_j=h_u-h_w$ for $j=uw$. Let $\rho=b_i^\top G b_i$ be the effective resistance between $a$ and $b$. The flow with values $\rho c_jv_j$ is a unit flow from $a$ to $b$. In particular,
\[
 \sum_j \rho c_jv_j^2=1.
\]
Let
\[
 \theta=\sum_j\rho c_jv_j^4,\qquad \nu_4=\sum_j p_jv_j^4.
\]
Since $|v_j|\leq1$, we have $0\leq\theta\leq1$. For each vertex $u$ let $\tau_u=2-\sum_{j\ni u}p_j$, and put $\varepsilon=\frac14\sum_u(-\tau_u)_+$. The sum of the degrees of any spanning tree gives $\sum_u\tau_u=2$. The degree bound on $x$ and~\eqref{eq:marg} imply
\[
 4\varepsilon\leq2\sum_j|p_j-x_j|\leq2\eta.
\]
We will only use $\varepsilon\leq\eta$.

\begin{lemma}[Voltage differences]\label{lem:voltage}
The second and fourth powers of the voltage differences satisfy
\begin{equation}\label{eq:volts}
 \nu\leq\frac56+\varepsilon+\frac23\theta,\qquad
 \nu_4\leq\frac{25}{36}(1+\varepsilon)+\frac{47}{72}\theta .
\end{equation}
\end{lemma}

\begin{proof}
Let $L$ be the full weighted Laplacian. Ground both $a$ and $b$, and let $S$ be the inverse of the principal submatrix of $L$ on the other vertices, extended by zero rows and columns at $a$ and $b$. Write $\sigma_u=S_{uu}$. The maximum principle applied to each column gives $S_{uw}\geq0$. If only $b$ is grounded, the corresponding extended inverse is $S+\rho hh^\top$. Indeed, its column at $a$ is $\rho h$ and its diagonal entry at $a$ is $\rho$. Taking the Schur complement of this entry in the inverse gives $S$ on the remaining vertices.

The potential difference produced by a unit flow between the endpoints of an edge is independent of the choice of ground. Applying~\eqref{eq:cov} with $b$ grounded gives, for $j=uw$,
\begin{equation}\label{eq:pj}
 p_j=c_j(\rho v_j^2+\sigma_u+\sigma_w-2S_{uw}).
\end{equation}
For an interior vertex $u$, the $u$th diagonal entry of $LS$ is one. Thus $\sum_{j=uw}c_j(\sigma_u-S_{uw})=1$, where the sum includes all edges at $u$ irrespective of orientation. Summing~\eqref{eq:pj} at $u$ yields
\begin{equation}\label{eq:sig}
 (L\sigma)_u=\tau_u+\sum_{j=uw}\rho c_jv_j^2.
\end{equation}

\paragraph{The second powers.}
Let $\phi(t)=t(1-t)$. At any interior vertex $u$, harmonicity gives
\[
 (L\phi(h))_u=\sum_{j=uw}c_jv_j^2.
\]
Dropping the nonpositive term involving $S_{uw}$ in~\eqref{eq:pj}, using the symmetry of $L$, and applying~\eqref{eq:sig}, we obtain
\begin{align}
 \nu
 &\leq\theta+\sigma^\top L\phi(h)\notag\\
 &=\theta+\sum_u\tau_u\phi(h_u)
       +\sum_{j=uw}\rho c_jv_j^2\big(\phi(h_u)+\phi(h_w)\big).
 \label{eq:nu}
\end{align}
There are no boundary terms since $\phi(0)=\phi(1)=\sigma_a=\sigma_b=0$. The middle sum is at most $(2+4\varepsilon)/4$.

For the last sum, orient every edge of nonzero voltage difference from its higher potential $y$ to its lower potential $x$. We have
\[
 2\int_x^y\phi(t)\,\dd t=(y-x)(\phi(x)+\phi(y))+\frac{(y-x)^3}{3}.
\]
Multiply this identity by the unit flow $\rho c_j(y-x)$ and sum over all the edges. The flow is conserved at each interior vertex. Hence the left-hand side sums to $2\int_0^1\phi(t)\,\dd t=1/3$, and the cubic terms on the right sum to $\theta/3$. The last sum in~\eqref{eq:nu} is therefore $(1-\theta)/3$. This proves the first inequality in~\eqref{eq:volts}.

\paragraph{The fourth powers.}
For $|x|,|y|\leq1/2$, let $F(x)=5x^4/3+5x^2/18$. A direct calculation gives
\begin{align*}
 &F(y)-F(x)-F'(x)(y-x)-(y-x)^4\\
 &\hspace{25mm}=(y-x)^2\left[4\left(x+\frac{2y}{3}\right)^2+
                       \frac5{18}(1-4y^2)\right]\geq0.
\end{align*}
Put $\psi_u=25/144-F(h_u-1/2)$. We have $0\leq\psi_u\leq25/144$ and $\psi_a=\psi_b=0$. For each interior $u$, apply the last inequality with $x=h_u-1/2$ and $y=h_w-1/2$ for each neighbor $w$. After multiplication by $c_j$ and summation, the linear terms vanish by harmonicity. Thus $(L\psi)_u\geq\sum_{j=uw}c_jv_j^4$. Using $\sigma_u\geq0$ and repeating the calculation in~\eqref{eq:nu} gives
\[
 \nu_4\leq\sum_u\tau_u\psi_u+
     \sum_{j=uw}\rho c_j v_j^2\big(v_j^4+\psi_u+\psi_w\big).
\]
Since $x^2+y^2\geq v_j^2/2$ and $x^4+y^4\geq v_j^4/8$, we have
\[
 v_j^4+\psi_u+\psi_w
 \leq\frac{25}{72}+\frac{19}{24}v_j^4-\frac5{36}v_j^2
 \leq\frac{25}{72}+\frac{47}{72}v_j^2 .
\]
The first sum is at most $(2+4\varepsilon)25/144$. Substituting the last bound into the second sum proves the second inequality in~\eqref{eq:volts}.
\end{proof}

In particular, $\nu\leq3/2+\eta$. We shall also use the fact that, when $\nu$ is close to $3/2$, the first inequality in~\eqref{eq:volts} forces $\theta$ to be close to one. We next show how a large $\theta$ helps us bound $\EE[P(Z)^2]$.

\subsection{The Moments of the Flow Adjustment}\label{sec:block}

Let $T_v=\diag(v_1,\ldots,v_m)$. Choose an orthonormal basis consisting first of a basis of the image of $\Pi$ and then of a basis of its kernel. In this basis write
\[
 \Pi=\begin{pmatrix}\Id&0\\0&0\end{pmatrix},\qquad
 T_v=\begin{pmatrix}A&U\\ U^\top&D_0\end{pmatrix},\qquad
 V_0=UU^\top,\qquad \Lambda=U^\top U .
\]
Put $w=\tr V_0$ and $e=\tr A^2$. Since $\nu=\tr(\Pi T_v^2)$, we have
\begin{equation}\label{eq:we}
 w+e=\nu.
\end{equation}
Let $\lambda_j$ denote the eigenvalues of $V_0$, including multiplicities. All lie in $[0,1]$ since $T_v^2\preceq\Id$.

\begin{lemma}[A direction in the image of the projection]\label{lem:direction}
We have
\[
 \lambda_{\max}(V_0)\geq\theta-e,\qquad
 \|AU+UD_0\|_{\Frob}^2\leq\nu_4-\theta^2.
\]
\end{lemma}

\begin{proof}
In the original edge coordinates, let $r_j=\sqrt{\rho c_j}\,v_j$. Then $r$ is a unit vector and $r=C^{1/2}D^\top Gb_i/\sqrt{\rho}$ belongs to the image of $\Pi$. Thus $r^\top T_v^2r=\theta$ is a Rayleigh quotient of the upper left block $A^2+V_0$ of $T_v^2$. This gives
\[
 \theta\leq e+\lambda_{\max}(V_0),\qquad
 \theta^2\leq\tr\big((A^2+V_0)^2\big).
\]
The upper right block of $T_v^2$ is $AU+UD_0$. Squaring $T_v^2$ and taking the trace of the upper left block gives
\[
 \nu_4=\tr(\Pi T_v^4)=\tr\big((A^2+V_0)^2\big)+\|AU+UD_0\|_{\Frob}^2.
\]
The second assertion follows.
\end{proof}

We now express the moments of $Z$ in terms of the blocks of $T_v$. Write $\langle A_1,A_2\rangle_{\Frob}=\tr(A_1^\top A_2)$ for the Frobenius inner product. Set
\[
 B_0=UD_0-AU .
\]

\begin{lemma}[Moments of $Z$]\label{lem:cumulants}
Let $\kappa_j$ be the $j$th cumulant of $Z$. Then
\begin{equation}\label{eq:cumulants}
 \kappa_2=w,\qquad
 \kappa_3=\langle U,B_0\rangle_{\Frob},\qquad
 \kappa_4=\|B_0\|_{\Frob}^2-2\tr(V_0^2).
\end{equation}
Consequently,
\begin{equation}\label{eq:fourth}
 \EE[P(Z)^2]=3w^2-\frac{13}{12}w+\frac49+\kappa_4+\kappa_3.
\end{equation}
\end{lemma}

\begin{proof}
Let $M_j$ be the upper left block of $T_v^j$ in the chosen basis. Substituting $t_j=\exp(tv_j)-1$ in~\eqref{eq:generating} shows that
\[
 \EE \exp\left(t\sum_j v_j I_j\right)
 =\det\big(\Id+\Pi(\exp(tT_v)-\Id)\big)
 =\det\left(\Id+\sum_{j\geq1}M_j\frac{t^j}{j!}\right).
\]
Centering the random variable only changes the linear term in the logarithm. Expanding $\log\det(\Id+X)=\tr\log(\Id+X)$ at zero and comparing the coefficients of $t^j/j!$ yields
\begin{align*}
 \kappa_2&=\tr(M_2-A^2),\\
 \kappa_3&=\tr(M_3-3AM_2+2A^3),\\
 \kappa_4&=\tr(M_4-4AM_3-3M_2^2+12A^2M_2-6A^4).
\end{align*}
By block multiplication,
\begin{align*}
 M_2&=A^2+V_0,\qquad
 M_3=A^3+AV_0+V_0A+UD_0U^\top,\\
 M_4&=M_2^2+(AU+UD_0)(AU+UD_0)^\top .
\end{align*}
Substitution and the cyclic property of the trace give $\kappa_2=\tr V_0$ and $\kappa_3=\tr(D_0\Lambda)-\tr(AV_0)$. For the fourth cumulant we obtain
\[
 \kappa_4=\|AU+UD_0\|_{\Frob}^2-4\tr(AUD_0U^\top)-2\tr(V_0^2)
 =\|UD_0-AU\|_{\Frob}^2-2\tr(V_0^2).
\]
This proves~\eqref{eq:cumulants}. Since $Z$ has mean zero, $\EE Z^2=w$, $\EE Z^3=\kappa_3$, and $\EE Z^4=\kappa_4+3w^2$. Expanding $(Z^2+Z/2-2/3)^2$ gives~\eqref{eq:fourth}.
\end{proof}

\subsection{Bounding the Fourth Moment}\label{sec:bounds}

It follows from~\eqref{eq:fourth} that it suffices to bound $\kappa_4+\kappa_3$. We do this by using both inequalities in Lemma~\ref{lem:direction}. The second one bounds a term in the expansion of $\kappa_4$. The first one will be useful when $w$ is large.

Put $x=\min\{1,\sqrt e\}$. For $0\leq u\leq1$, let
\[
 G_x(u)=u^2\left[-2-\frac{1}{1+x}
         +\frac4{11}\left(\frac52-\frac{2u}{1+x}\right)^2\right].
\]
The expression in brackets is decreasing in $u$ and is at most $-5/2+25/11<0$. Thus $G_x(u)$ is nonpositive and nonincreasing in $u$.

\begin{lemma}[A bound using the eigenvalues of $V_0$]\label{lem:spectral}
For $x$ and $G_x$ defined above, we have
\begin{equation}\label{eq:sharp}
 \EE[P(Z)^2]\leq
 3w^2-\frac{w}{12}+\frac49+\nu_4-\theta^2+\frac{11e}{4}
          +\sum_j G_x(\lambda_j).
\end{equation}
\end{lemma}

\begin{proof}
Put $J_1=2UD_0U^\top+V_0/2$. By Lemma~\ref{lem:direction} and the expansion of $\kappa_4$ in Lemma~\ref{lem:cumulants},
\begin{align*}
 \kappa_4+\kappa_3
 &\leq \nu_4-\theta^2-2\tr(V_0^2)+\tr(D_0\Lambda)-2\tr(AJ_1)\\
 &\leq \nu_4-\theta^2-2\tr(V_0^2)+\tr(D_0\Lambda)
       +\frac{11}{4}e+\frac4{11}\tr(J_1^2).
\end{align*}
Here the last inequality follows by completing the square.

Since $\|A\|_{\rm op}\leq\min\{\|T_v\|_{\rm op},\sqrt e\}\leq x$, replacing the upper left block in each of $\Id\pm T_v$ by $(1+x)\Id$ preserves positive semidefiniteness. Taking the Schur complements gives
\[
 -\left(\Id-\frac{\Lambda}{1+x}\right)\preceq D_0
 \preceq \Id-\frac{\Lambda}{1+x}.
\]
Multiplying the upper bound by $\Lambda$ and taking the trace, we obtain
\[
 \tr(D_0\Lambda)\leq w-\frac{\tr(V_0^2)}{1+x}.
\]
Also, bounding $UD_0U^\top$ from both sides gives $-M\preceq J_1\preceq M$, where
\[
 M=\frac52 V_0-\frac{2V_0^2}{1+x}.
\]
The trace of the product of two positive semidefinite matrices is nonnegative. Thus
\[
 0\leq\tr\big((M-J_1)(M+J_1)\big)=\tr(M^2)-\tr(J_1^2).
\]
Substituting these two trace bounds into~\eqref{eq:fourth} and writing $\tr(M^2)$ in terms of the eigenvalues of $V_0$ yields~\eqref{eq:sharp}.
\end{proof}

We now explain why the last term in~\eqref{eq:sharp} is useful. By~\eqref{eq:we} and Lemma~\ref{lem:voltage},
\begin{equation}\label{eq:tradeoff}
 w+e\leq\frac56+\frac23\theta+\varepsilon.
\end{equation}
When $w$ is small, dropping the last term in~\eqref{eq:sharp} already gives the desired bound. When $w$ is large,~\eqref{eq:tradeoff} forces $\theta$ to be larger than $e$. In this case at least one eigenvalue of $V_0$ is large, and we can use the corresponding negative term in~\eqref{eq:sharp}.

\begin{proof}[Proof of Lemma~\ref{lem:moment}]
The bound on $\nu$ follows from Lemma~\ref{lem:voltage}. Substituting the bound on $\nu_4$ from the same lemma into~\eqref{eq:sharp}, we have
\begin{equation}\label{eq:moment-start}
 \EE[P(Z)^2]\leq
 3w^2-\frac{w}{12}+\frac{41}{36}
 +\frac{47\theta}{72}-\theta^2+\frac{11e}{4}
 +\sum_j G_x(\lambda_j)+\frac{25}{36}\varepsilon .
\end{equation}

\paragraph{Case 1. $w\leq17/18$.}
Since $G_x(\lambda_j)\leq0$, replacing $e$ by its upper bound in~\eqref{eq:tradeoff} gives
\[
 \EE[P(Z)^2]\leq
 w\left(3w-\frac{17}{6}\right)
 +\frac{247}{72}+\frac{179}{72}\theta-\theta^2+\frac{31}{9}\varepsilon
 \leq\frac{59}{12}+\frac{31}{9}\varepsilon .
\]
The first term is nonpositive and the expression in $\theta$ is increasing on $[0,1]$. Since $59/12<101/20$ and $\varepsilon\leq\eta$, the claim follows.

\paragraph{Case 2. $w>17/18$.}
By~\eqref{eq:tradeoff} and $\varepsilon\leq 1/1000$, we have $e<2\theta/3\leq\theta$. Thus $x=\sqrt e$ and $0<\ell:=\theta-e\leq1$. Since $\lambda_{\max}(V_0)\geq\ell$ by Lemma~\ref{lem:direction}, we have
\[
 \sum_jG_x(\lambda_j)\leq G_x(\lambda_{\max}(V_0))\leq G_x(\ell).
\]
Also, $w\leq w_*+\varepsilon$, where
\[
 w_*=\frac56+\frac23\theta-e=\frac{5+4\ell-2x^2}{6}.
\]
The function $3w^2-w/12$ is increasing for $w>17/18$. Substituting $w_*+\varepsilon$ for $w$ in~\eqref{eq:moment-start} and using $w_*\leq3/2$ gives
\begin{equation}\label{eq:scalar}
 \EE[P(Z)^2]\leq
 3w_*^2-\frac{w_*}{12}+\frac{41}{36}
 +\frac{47\theta}{72}-\theta^2+\frac{11x^2}{4}+G_x(\ell)+10\eta ,
\end{equation}
where the terms involving $\varepsilon$ sum to at most $(9+3\varepsilon+25/36)\varepsilon\leq10\eta$.

It remains to show that the expression preceding $10\eta$ in~\eqref{eq:scalar} is at most $101/20$. Subtract this expression from $101/20$ and multiply the difference by $(1+x)^2$. Since $\theta=x^2+\ell$, the resulting polynomial is
\begin{align*}
 R(x,\ell)
 &=(1+x)^2\left[\frac{683}{360}+\frac23 x^4-\frac{127}{72}x^2
       +\left(\frac{10}{3}x^2-\frac{283}{72}\right)\ell-\frac{20}{33}\ell^2\right]\\
 &\qquad +(1+x)\left(\ell^2+\frac{40}{11}\ell^3\right)-\frac{16}{11}\ell^4.
\end{align*}
To show that $R(x,\ell)\geq0$ on $[0,1]^2$, we bound it from below by a quadratic in $\ell$ having the same value and slope at $\ell=3/4$. Put $y=\ell-3/4$, $a(x)=R(x,3/4)$ and $b(x)=(\partial R/\partial\ell)(x,3/4)$. Expanding in $y$ gives
\begin{align*}
 R(x,\ell)
 &=a(x)+b(x)y+2(1+x)^2y^2\\
 &\quad +y^2\left[\frac{46+41x-86x^2}{33}
              +\frac{8\ell}{11}(2-2\ell+5x)\right].
\end{align*}
The last line is nonnegative since $46+41x-86x^2\geq46-45x\geq1$. By completing the square, it suffices to prove that
\[
 D(x)=8(1+x)^2a(x)-b(x)^2\geq0 .
\]

Write $u=x-2/5$ and $D(x)=\sum_{j=0}^8 \gamma_j u^j$. Direct expansion gives
\[
\begin{gathered}
 \gamma_0>1/8,\quad 0<\gamma_1<2,\quad \gamma_2>60,\quad 0<\gamma_3<175,\quad \gamma_4>155,\\
 -12<\gamma_5<0,\quad -88<\gamma_6<0,\quad -42<\gamma_7<0,\quad -6<\gamma_8<0.
\end{gathered}
\]
If $0\leq u\leq3/5$, the sum of the last five terms is at least $(155-12-88-42-6)u^4\geq0$. If $-2/5\leq u<0$, the terms of degrees five and seven are positive and
\[
 \gamma_4+\gamma_6u^2+\gamma_8u^4\geq155-88(2/5)^2-6(2/5)^4>140.
\]
Consequently, in the latter case,
\[
 D(x)\geq\frac18+2u+u^2(60+175u+140u^2)
       \geq\frac18+2u+12u^2>0,
\]
where the quadratic in parentheses is increasing on $[-2/5,0]$ and exceeds $12$ at $-2/5$. This proves the desired bound in~\eqref{eq:scalar} and completes the proof.
\end{proof}

\section{Conclusions}

He and Zhang~\cite{HZ} obtained a $3.25$-approximation algorithm for the $k$-delivery TSP by matching points on a given TSP tour. In this paper, we take the transportation requirements into account when constructing the tour. By choosing a spanning tree and adjusting the flow according to the selected edges, we improve the approximation ratio to $3.01$. It would be interesting to find out whether the ratio can be reduced to $3$. In particular, can one bound the total cost of the reverse flows more tightly by considering several edges together?

\clearpage
\section*{AI Usage Statement}
The authors report that Astra 6.3 generated the entire manuscript. They currently understand only parts of it.

\clearpage
\appendix
\small

\section{Implementation of the Scaling Step}\label{app:precision}

We give the details of the two calculations used in the proof of Lemma~\ref{lem:fit}. We first specify the precision to which the conductances are stored between iterations. This precision in turn determines how many bisection steps suffice to find the scaling factor in~\eqref{eq:delta}.

\paragraph{Keeping the conductances of polynomial size.}
We describe a rounding step after each scaling. Put $R=2b+12m+24$. Reorder the new conductances in nonincreasing order, say $c_1\geq\cdots\geq c_m$. We may normalize the largest to one since a common scaling does not change the tree probabilities. Replace each ratio $c_i/c_{i+1}$ greater than $2^R$ by $2^R$ and reconstruct the conductances from these ratios with largest value one.

To bound the effect of this change, let $E_i$ be the first $i$ edges in the new order. The greedy spanning tree $T^*$ obtained by scanning this order contains a maximum possible number of edges of every $E_i$. Indeed, at each stage the edges already selected form a maximal forest of $E_i$. For a tree $T$, put $d_i'=|T^*\cap E_i|-|T\cap E_i|\geq0$. Since $T$ and $T^*$ have the same size, their weight ratio is
\[
 \frac{\prod_{j\in T}c_j}{\prod_{j\in T^*}c_j}
 =\prod_{i=1}^{m-1}(c_i/c_{i+1})^{-d_i'}.
\]
This ratio can only increase when a ratio is truncated. If it changes, it is at most $2^{-R}$ both before and after truncation. There are at most $2^m$ trees and the relative weight of $T^*$ is one. Thus the total relative weight increases by at most $2^{m-R}$ and each edge probability changes by at most $2^{m-R}$.

The smallest conductance is now at least $2^{-(m-1)R}$. Round each conductance down to a multiple of $2^{-(m+1)R}$. Each tree loses at most a fraction $m2^{-R}$ of its weight. After normalization each edge probability changes by at most $2m2^{-R}$. As all probabilities and $x_i$ lie in $[0,1]$, the two rounding operations together increase the squared error by at most
\[
 2m(2^m+2m)2^{-R}<\frac{2^{-2b}}{8m^2}<\frac{a^2}{8},
\]
where the last inequality uses $a>2^{-b}/m$. All rounded conductances are positive, at most one, and have $O(mR)$ bits.

\paragraph{Computing the scaling factor.}
At the start of each iteration the weight of every spanning tree lies between $2^{-L}$ and $1$, where we may take $L=m(m+1)R$. Let $t_0=2^{-L-b-4m-6}$. After scaling by $t_0$, the weight of any tree using the minimum number $r$ of edges of $S$ is at least $2^{-L}t_0^r$. The total weight of the trees using more than $r$ such edges is at most $2^mt_0^{r+1}$. Thus the expected number of edges of $S$ at $t_0$ is at most
\[
 r+m2^{m+L}t_0<r+a/8.
\]
The decrease at $t_0$ exceeds $3a/8$. On $[t_0,1]$ the derivative of the expected number of edges of $S$ with respect to $t$ is the variance of this number divided by $t$, and is at most $m^2/t_0$. Hence bisection using rational midpoints finds a value satisfying~\eqref{eq:delta} in $O(\log(m^2/(at_0)))$ steps. Each trial scales the original conductances of the current iteration, and its probabilities are computed by rational matrix operations.

\begin{thebibliography}{99}

\bibitem{AB}
Shoshana Anily and Julien Bramel.
Approximation algorithms for the capacitated traveling salesman problem with pickups and deliveries.
\emph{Naval Research Logistics}, 46(6):654--670, 1999.

\bibitem{Asadpour}
Arash Asadpour, Michel X. Goemans, Aleksander M{\k a}dry, Shayan Oveis Gharan, and Amin Saberi.
An $O(\log n/\log\log n)$-approximation algorithm for the asymmetric traveling salesman problem.
\emph{Operations Research}, 65(4):1043--1061, 2017. \doi{10.1287/opre.2017.1603}.

\bibitem{BH}
Binay Bhattacharya and Yuzhuang Hu.
$k$-delivery traveling salesman problem on tree networks.
In \emph{FSTTCS 2012}, volume 18 of LIPIcs, pages 325--336, 2012.
\doi{10.4230/LIPIcs.FSTTCS.2012.325}.

\bibitem{BP}
Robert Burton and Robin Pemantle.
Local characteristics, entropy and limit theorems for spanning trees and domino tilings via transfer-impedances.
\emph{The Annals of Probability}, 21(3):1329--1371, 1993.
\doi{10.1214/aop/1176989121}.

\bibitem{CM}
Prasad Chalasani and Rajeev Motwani.
Approximating capacitated routing and delivery problems.
\emph{SIAM Journal on Computing}, 28(6):2133--2149, 1999.
\doi{10.1137/S0097539795295468}.

\bibitem{CKR}
Moses Charikar, Samir Khuller, and Balaji Raghavachari.
Algorithms for capacitated vehicle routing.
\emph{SIAM Journal on Computing}, 31(3):665--682, 2001.
\doi{10.1137/S0097539701392056}.

\bibitem{Christofides}
Nicos Christofides.
Worst-case analysis of a new heuristic for the travelling salesman problem.
Technical Report 388, Graduate School of Industrial Administration, Carnegie-Mellon University, 1976.

\bibitem{EJ}
Jack Edmonds and Ellis L. Johnson.
Matching, Euler tours and the Chinese postman.
\emph{Mathematical Programming}, 5:88--124, 1973.
\doi{10.1007/BF01580113}.

\bibitem{GZ}
Jinxiang Gan and Guochuan Zhang.
The $k$-delivery traveling salesman problem: Revisited.
In \emph{COCOA 2019}, volume 11949 of LNCS, pages 197--209, 2019.
\doi{10.1007/978-3-030-36412-0_16}.

\bibitem{GLS}
Martin Gr\"otschel, L\'aszl\'o Lov\'asz, and Alexander Schrijver.
\emph{Geometric Algorithms and Combinatorial Optimization}.
Second edition, Springer, 1993. \doi{10.1007/978-3-642-78240-4}.

\bibitem{HZ}
Jiajun He and Guochuan Zhang.
A better approximation algorithm for $k$-delivery traveling salesman problem.
\href{https://arxiv.org/abs/2611.40818}{arXiv:2611.40818}, 2026. Revised manuscript.

\bibitem{KKO}
Anna R. Karlin, Nathan Klein, and Shayan Oveis Gharan.
A (slightly) improved approximation algorithm for metric TSP.
In \emph{Proceedings of the 53rd Annual ACM SIGACT Symposium on Theory of Computing},
pages 32--45, 2021. \doi{10.1145/3406325.3451009}.

\bibitem{OSS}
Shayan Oveis Gharan, Amin Saberi, and Mohit Singh.
A randomized rounding approach to the traveling salesman problem.
In \emph{Proceedings of the 52nd Annual IEEE Symposium on Foundations of Computer Science},
pages 550--559, 2011. \doi{10.1109/FOCS.2011.80}.

\bibitem{PDH}
Sophie N. Parragh, Karl F. Doerner, and Richard F. Hartl.
A survey on pickup and delivery problems. Part II: Transportation between pickup and delivery locations.
\emph{Journal f\"ur Betriebswirtschaft}, 58(2):81--117, 2008.
\doi{10.1007/s11301-008-0036-4}.

\bibitem{Schrijver}
Alexander Schrijver.
\emph{Combinatorial Optimization: Polyhedra and Efficiency}.
Springer, 2003.

\bibitem{WLX}
Fan Wang, Andrew Lim, and Zhou Xu.
The one-commodity pickup and delivery travelling salesman problem on a path or a tree.
\emph{Networks}, 48(1):24--35, 2006. \doi{10.1002/net.20116}.

\end{thebibliography}
\end{document}